\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact Arithmetic PIR and Additive Point Functions over Fixed Finite Abelian Groups},pdfauthor={Guy Zyskind}}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont Exact Arithmetic PIR and Additive Point Functions\\[2pt] over Fixed Finite Abelian Groups}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.1em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}

\begin{abstract}
Can a perfectly private retrieval protocol use polylogarithmic
communication when the servers and client must combine records
by addition in a prescribed group? We give a one-round protocol for
every fixed finite abelian group and every fixed number $k\ge2$ of
replicas. Any $k-1$ queries jointly hide the target. Reconstruction
is exact. Both directions of communication and expected client work
are polynomial in $n=\max(4,\lceil\log_2 N\rceil)$ for $N$ records.

One family evaluates a unit answer in $2^{O(n/\log n)}$ bit
operations. The same queries support a sequential scan of packed
data in $O(N/\log n)$ operations on words of $\Theta(n)$ bits.
Another family admits polynomial preprocessing and $O(N^\epsilon)$
online work per request for any prescribed constant $\epsilon>0$.
We obtain perfectly private additive distributed point functions
with polylogarithmic keys for every fixed corruption family in which
no two allowed coalitions cover the parties.

Over $\mathbb Z/p^a\mathbb Z$ two masks agree in the residue field.
One gives an exact shift by a digit and the other permits elimination
of that shift from a product. We correct each failed field identity
locally. Every such correction contributes a factor of $p$, so a
surviving term requires at most $a-1$ changes of the mask tables.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai}
The author proposed combining Bogner's approach to private
information retrieval with his earlier work on fast server
evaluation. He asked how far these methods extend to distributed
point functions, directed the comparison with earlier protocols
and requested independent attempts to find errors in the proofs.

OpenAI's Codex developed the coupled masks, the local corrections
for prime powers and the ordered evaluation argument. It adapted
the preprocessing and scan algorithms to rings, wrote the manuscript
and prepared the finite tests. Separate Codex reviews examined
the reductions and their cost. Codex used Lean to check the
algebraic identities listed in the appendix.

\clearpage
\pagenumbering{arabic}
\section{Introduction}
A database contains $N$ elements of a finite abelian group $G$.
A client wants $x_\alpha$ without revealing $\alpha$ to any $k-1$
of the $k$ replicas. Suppose the servers can form integer linear
combinations of records and the client must reconstruct by an
integer linear combination of the replies. Can both communication
costs be polynomial in $\log N$? This restriction matters even for
$G=\mathbb Z/4\mathbb Z$. A client can retrieve the two bits separately
and handle the carries privately. That procedure gives no additive
sharing of a point function over $G$.

We answer the question affirmatively for every fixed $G$. We use
the word arithmetic for linearity of the answer in the database
and of reconstruction in the answers. Local computations on query
coefficients may use digits and arbitrary functions on fixed finite
sets. Throughout, $\log$ has base two and $n=\max(4,\lceil\log N\rceil)$.
For a primary component killed by $p^a$ put
$R=\mathbb Z/p^a\mathbb Z$. A unit answer at index $z$ is a vector
$A_i(q_i,z)$ over $R$. Server $i$ returns the group vector
$\sum_z A_i(q_i,z)x_z$. The client uses coefficient vectors $c_i$.
On every tape our schemes satisfy
\begin{equation}\label{eq:unit}
  \sum_{i=1}^k\langle c_i,A_i(q_i,z)\rangle=[z=\alpha]\qquad(z\in[N])
  \quad\text{in }R .
\end{equation}
This identity implies exact reconstruction by distributivity.
The primary projections on a group of fixed exponent are integer
multiples of the identity by the Chinese remainder theorem. We run
the component protocols independently.

\begin{theorem}[Retrieval]\label{th:pir}
Fix $G$ and $k\ge2$. There are one-round protocols satisfying
\eqref{eq:unit} on each primary component, with perfect joint
privacy against any $k-1$ servers. The upload and download in bits,
client computation and number of uniform ring samples are
$n^{O(1)}$ per request. There are two choices of queries.
\begin{enumerate}
\item A whole unit answer costs $2^{O(n/\log n)}$ bit operations.
A sequential read of the packed database answers up to
$2^{c n/\log n}$ independent requests in $O(N/\log n)$ word
operations per server, with $2^{O(n/\log n)}$ temporary bits,
for some $c>0$. An $O(N)$-bit linear encoding reduces the online
cost to $O(N/n)$ word operations.
\item For any fixed $\epsilon>0$ one can instead answer a single
request in $O(N^\epsilon)$ online bit operations after polynomial
preprocessing and storage. This includes computing the nonadaptive
probe addresses for random access to polynomial storage.
\end{enumerate}
For either family and any fixed $\tau>0$, with parameters chosen
accordingly, a batch of up to $N^\nu$ requests for some $\nu>0$
costs $O(N)$ word operations in one sequential read of the data,
or $O(N/n)$ in one read of a linear encoding of $O(N)$ bits.
These scans use $O(N^\tau)$ temporary bits. Encodings take $O(N)$
word operations to prepare.
\end{theorem}

A word has $\Theta(n)$ bits and supports addressing, addition,
shifts and Boolean operations in constant time. Constants and
polynomial degrees may depend on the fixed parameters.
Exact sampling from unbiased random bits has polynomial expected cost
by rejection. For the finitely many small sizes in each construction
one may retrieve the entire database with constant queries, using
the target only in the client weights. We pad addresses to $n$
bits and pad partial blocks with zeros. Only the first $2^n$ cells
need be scanned. We use a constant factor more cells when balancing
a fixed number of address parts.

\begin{theorem}[Additive point functions]\label{th:dpf}
Fix a nonempty downward-closed family of possible corruptions
on a fixed set of parties. Suppose no two members cover the parties.
For every fixed finite abelian group $G$ there is a perfect sharing
of $z\mapsto\beta[z=\alpha]$ with additive reconstruction.
Each allowed coalition's keys jointly hide $(\alpha,\beta)$, including
when $\beta=0$. Keys and expected generation time are polynomial in
$n$. The same keys give $2^{O(n/\log n)}$ bit operations per point
and $O(N/\log n)$ packed word operations for the full domain with
$2^{O(n/\log n)}$ temporary bits per party.
\end{theorem}

\subsection{Prior bounds and scope}
Write $Q=2^{O((\log n)^2)}$. Li~\cite{Li} gives information-theoretic
additive point functions over finite abelian groups with $Q$-bit
keys at fixed parameters, subpolynomial point evaluation and a
separate dependence on the group size. We reduce the dependence
on $N$ to a polynomial in $n$ for fixed groups. We do not obtain
a uniform polynomial as the exponent of $G$ varies. Wang~\cite{Wang}
gives two-server arithmetic retrieval with $Q$ field elements and
negligible error, uniformly over all finite fields, and a zero-error
variant with $\log Q$ enlarged by a factor of order $\log\log n$.
That work imposes a common arithmetic circuit model across fields.
Our queries can depend on the characteristic and precision.
The three-query integer construction~\cite{Int} works simultaneously
for all abelian groups and uses one group element per reply.
Here each server can send a vector.

Bogner~\cite{B} obtained polylogarithmic communication for two
servers on bits. The binary protocols of~\cite{Binary} combine
polynomial masks with ordered products to bound local work, extending
the scan and preprocessing approaches of~\cite{Z,D}. We refer to
the version of~\cite{Binary} specified in the bibliography for
its combinatorial circuit and access lemmas. The case of exponent
two already follows from that paper. The present result concerns
the arithmetic of higher prime powers and other characteristics.
It makes no claim of a smaller explicit binary communication
exponent or of a practical crossover.

\subsection{Proof idea}
Expand the address test as a product of small sums. A term has a
word of factors at one server and a list arriving from another.
A pass either places the whole product at the incoming server
up to a client coefficient, or shortens the incoming list, with
a bounded number of exceptions. The difficulty is reusing
polynomially many masks through logarithmically many passes.
Two different identities use the Frobenius map. One packs two
factors into a coefficient of a single power. The other replaces
a raw mask by slots for the next pass and a polynomial that can
be evaluated at either endpoint. Both identities can fail in $R$.

We use Li's observation~\cite[Section~8]{Li} that a residual with
a factor of $p$ can occur only a bounded number of times on a
surviving path. To apply this observation to reused masks we need
each exceptional coefficient to be computable by just one endpoint.
We couple two lifts modulo $p$, correct a finite range of Laurent
coefficients at the old endpoint, and correct a fused pair at the
incoming endpoint. The latter correction must annihilate constants
in the residual map. Each exceptional pass can then start fresh
tables, leaving ordinary passes on a common fixed dictionary.

Sections~2--5 give the algebra and its privacy proof. Section~6
uses short packets and ordered evaluation for the first family.
Section~7 gives a separate preprocessing proof with bounded-size
packets. Section~8 proves the scan bounds. Section~9 gives the
point functions, and Appendix~A gives an explicit two-server
batch bound for a third choice of queries.

\section{Products, masks and restarts}

Divide the address from the low end into $t$ consecutive blocks
of $b$ bits, using the lengths of Section~6 or~7. The client shares
each block unit vector uniformly subject to its sum over $R$, with
independent coins across blocks. For the local share entries $u_{i,r}$
we have
\[
 [z=\alpha]=\prod_{r=1}^t\sum_{i=1}^k u_{i,r}(z_r)
 =\sum_{\sigma\in[k]^t}\prod_{i=1}^k\prod_{r:\sigma(r)=i}u_{i,r}(z_r).
\]
Start with server 1 as owner. Visit the others in order. List the
factors at each server in increasing block order. Expand a raw
entry using the binary digits of its least nonnegative integer
representative with weights $1,2,4,\ldots$ in $R$. This is exact
also for odd $p$. The assignments and digit indices give $2^{O(t)}$
formal choices. Only the $kt2^b$ entries and the later mask arrays
are sent. We call a local table of named entries a dictionary.
Both the client and the server holding it can evaluate it.

As in~\cite[Section~2]{Binary}, terms contain a product at one old owner
(Alice) and a list at an incoming owner (Bob). A word means a product of named
entries. Names are selected using public choices and the record index only. At
the start of a new pass sequence, expand each old entry into one bit per
summand with its scalar weight. Put all possible bit names into the dictionary
$y$ of length $m$, with a permanent one for padding. Bob's input dictionary
has length $u$ and may contain arbitrary ring elements. The early passes below
use only Boolean incoming names. Write

\[
U(Z)=\sum_{i<m} y_i Z^i,\qquad W(T)=\sum_{j<u} a_j T^j.
\]

Reserve a polynomial cap $L$ on cumulative occurrences in a pass sequence as
specified below. Take $T_0=mL$, $R_0=T_0+m$, and powers of $p$ satisfying
$M>T_0+LR_0$ and $Q>uL$, choosing the least in each case. Each old slot has
the value

\[
g_{e,i}=\operatorname{rep}_p([Z^i]U^e)\in D=\{0,\ldots,p-1\}\subset R,\qquad 1\le e\le M .
\]

Here $\operatorname{rep}_p$ is the least representative after reduction modulo
$p$. Take $0\le i\le me$, allowing zero coefficients. The initial bits occur
at $e=1$. Bob's rows include $w_\rho=[T^j]W^f$ for every $1\le f\le(1+Q)L$,
$0\le j\le uf$.

\subsection{Two coupled masks}

For each $\rho=(f,j)$ make one independent array with polynomials $P_r$
through $M^2$ of degree at most $mr$, and $R_{r,k}$ of degree at most $m$ for
$0\le r<M^2$ and $0\le k\le mr$. Set $P_0=0$ exactly. Impose the following
relations for $0\le r<M^2$ and $1\le e\le M$, respectively, only modulo $p$.
Within a row the summation index $k$ is local.

\[
\sum_k Z^k R_{r,k}\equiv P_{r+1}, \qquad
 P_{eM}\equiv P_e(Z^M).
\]

Add an array $B_{\rho,e,i}\equiv[Z^i]P_e\bmod p$ with the same slot ranges as
$g$. This entire tuple is sampled uniformly by solving homogeneous equations
over the residue field and giving each free lift independent high digits. The
resulting space is an additive subgroup. Alice receives this tuple.

Let $V_y$ have $P_r=U^r,\ R_{r,k}=U\cdot([Z^k]U^r)$ and let $V_0$ be the tuple
for zero. Bob receives the polynomial array translated by $w_\rho(V_y-V_0)$
and the slot array $C=B+w_\rho g$. This is a subgroup translation since the
Frobenius constraint is true in the residue field and $g$ is precisely the
required residue. Bob restores $w_\rho V_0$ in the polynomial array, known
from his history. Call the restored entries $P^C,R^C$. These choices enforce
two exact identities in $R$.

\[
\begin{aligned} C_{\rho,e,i}&=B_{\rho,e,i}+w_\rho g_{e,i},\\
 S_{\rho,r,k}&=R_{r,k}-U\cdot([Z^k]P_r)
 =R^C_{r,k}-U\cdot([Z^k]P^C_r).\end{aligned}
\]

Write $\widehat S=R^C_{r,k}-X\cdot([Z^k]P^C_r)$. Alice can use $S$, and Bob
can use $\widehat S$ before substitution. Independent sampling of the two
arrays without their shared residue constraint would invalidate the next step.

\subsection{Removing the raw masks together}

\begin{lemma}[Simultaneous replacement]\label{lem:window}
In a product of at most $L$ raw masks one can replace each
mask either by two old slots and one deferred polynomial, or by an
old local entry times $p$. One additive degree test suffices for all
replacements in a pass, even in the presence of previously deferred
factors. Here $L$ bounds their cumulative number.
\end{lemma}
\begin{proof}
Carry a coefficient $[Z^c]H$ of a product of at most $L$ factors $S$ with
$0\le c\le T_0$. Initially $H=1,c=0$. For one raw mask $B_{\rho,e,i}$ form the
Laurent polynomial

\[
 F=\sum_{r=0}^{eM-1}\sum_{k=0}^{mr}
      Z^{k-Mi}\bar U_v(Z)\bar U_b(Z^M) S_{\rho,r,k}(Z),
\]

where $eM-1-r=v+Mb$ with $0\le v,b<M$, $\bar U_v$ has coefficients $g_{v,j}$
and $\bar U_0=1$. Modulo $p$ the inner sum of shifted $S$ is $P_{r+1}-UP_r$.
Telescoping and Frobenius give $F\equiv Z^{-Mi} P_e(Z^M)$. Expand both $\bar
U$ factors and discard summands with shift $\Delta=k-Mi+j+Ml<-R_0$, where
$j,l$ are their coefficient indices. This cannot affect any coefficient from
$-T_0$ upward. Call the retained sum $F'$.

For $-T_0\le h<M$ define one extra Alice entry for this row, slot and degree,

\[
 E_h=\frac{[h=0]B_{\rho,e,i}-[Z^h]F'}p .
\]

The numerator belongs to $pR$. Take its least representative, divide as an
integer and re-embed. No inverse of $p$ is used. The corrected polynomial
$F^\star=F'+p\sum_h E_h Z^h$ has constant term exactly $B_{\rho,e,i}$ and
support in $[-R_0,-T_0-1]\cup\{0\}\cup[M,\infty)$. Every entry is a
polynomial-time function of Alice's history. A table of all entries is
polynomial in $n$.

For at most $L$ such polynomials the coefficient of $H\prod F^\star$ at $c$
equals $([Z^c]H)\prod B$. A positive tail cannot be offset by all the negative
shifts, and a negative shift alone cannot be offset by $H$. Thus one additive
degree test suffices for the entire pass. An ordinary choice supplies two old
slots, a deferred $S$ and a shift. A correction supplies a single Alice entry,
a shift, and a factor $p$. Use ones to pad the slots and deferred factors to
any common layout. The support argument is made after summation for each mask.
It does not discard individual contributions near the center. It permits
repeated names and masks.

In detail choose the new target $c'=c-\sum\Delta$, using
$\Delta=h$ for a correction. Keep $0\le c'\le T_0$, since the
product of the old $H$ and all newly selected $S$ factors has
degree at most $mL$. The term is the product of the selected
slots and corrections times the coefficient at $c'$ of this
combined polynomial. This follows directly by extracting degree
$c$ before distributing the sum. In particular the negative tail
times $H$ has degree strictly below zero, while a positive tail
begins above $T_0$ even after all negative shifts.
\end{proof}

\subsection{Restart rule}

When a correction marked with $p$ occurs, finish the current pass, take the
indicated coefficient of the accumulated $H$ at the new target $c^{\prime}$,
including all factors deferred before this pass, on Alice's side, and put its
selected local factors with all remaining old slots in a new Alice word. Start
the next pass sequence at the same two owners with fresh arrays, the current
Bob list as its incoming word, and $H=1$. Re-expand old entries into bits at
this point. A coefficient of $S$ has a representation as a sum of terms
involving at most two local entries. Bob powers or exceptional entries
remaining after a pass are local to Bob. Include all such names in the
appropriate next input dictionaries.

Specifically, a successful Bob term may exit directly even if marked.
A continuing marked pass restarts before testing the new lists.
If a small packet in Section~6 already supplied a mark, keep all
new raw masks as Alice entries without replacing any in that pass,
and discharge the inherited $H$ at its inherited target. Otherwise
complete the simultaneous replacement throughout the pass, even
if a mark occurs during replacement. The restart keeps every
factor of $p$ in the scalar.
At most $a-1$ marked factors can appear on a nonzero branch, across the whole
computation. An event is marked syntactically even when its numerical value is
zero. A restart is permitted to expand the polynomial degree of the
dictionaries because the number of restarts is fixed. For the ordinary
unmarked path the same mask space is reused throughout a pass sequence. It is
essential to avoid any growth of the dictionary per ordinary pass.

For an Alice exit evaluate $H$ directly. For a Bob exit, for his local product
$I$ use the exact identity

\[
 I[Z^c]H=\sum_{j\le L,\ l\le mj} ([Z^l]U^j)\,
 I[Z^{c-l}X^j]\widehat H .
\]

The first factor is a client coefficient. Alice may similarly finish with a
single remaining Bob factor as a client coefficient. These coefficients use
actual powers in the ring. The rounded powers occur only in specified slots.
Test an empty old word first, giving Bob the entire remaining product, even if
both words are empty. Next test an incoming length of zero or one, giving
Alice the old product with the indicated client weight, using weight one for
an empty list. A postponed list of several untouched incoming bits is handled
by an Alice exit with that list set aside, without putting the list in the
decoder.

\section{The late reduction over a ring}

\begin{lemma}[Pair reduction]\label{lem:pair}
With $d>0$ old slots and $s\ge2$ incoming factors a pass either
exits at Bob or leaves at most $s-\lceil\lfloor s/2\rfloor/2\rceil$
incoming factors. Its total number of new local factors before
discharging previous deferred factors is $O_p(d+s)$.
\end{lemma}
\begin{proof}
Here the old length $d$ can be any polynomial in $n$. Pair consecutive
incoming factors, carrying the last one unchanged if necessary. In a pair with
values $[T^j]W^f,[T^{j'}]W^{f'}$, $f,f'\le L$, put

\[
 A=([T^j]W^f)([T^{j'}]W^{f'}),\quad
 b=j+Qj',\quad E=f+Qf',\quad \widehat A=[T^b]W^E.
\]

The degree bound $uf<Q$ and Frobenius give $A\equiv\widehat A\bmod p$. Bob can
tabulate $D_A=(A-\widehat A)/p$ using the representative convention in
Section~2. Ignoring this term would already fail over $\mathbb Z/4$.

\subsection{A linear functional for one pair}

Use the free module of functions on $D^d$ with its monomial basis of
individual degrees $<p$. Differences of distinct digits are units in $R$, so
the Lagrange formula gives this basis even over the ring. Repeat a slot as
often as its exponent in a basis monomial. For each occurrence $\lambda$ form
polynomials $X_r$ and $Y_r$ whose coefficients are $B_{(r,j),\lambda}$ and
$C_{(r,j),\lambda}$ for $r\ge1$. Set $X_0=-g_\lambda$ and $Y_0=0$. We have

\[
 K_r=Y_r-WY_{r-1}=X_r-WX_{r-1},\qquad
 W^e g_\lambda=\sum_{r=1}^e K_r W^{e-r}-X_e.
\]

Here $Y_r=X_r+W^r g_\lambda$ holds also for $r=0$ by the two starting
conventions. Summing the differences proves the second identity, including at
$e=0$. Start with $e=E$. At a selected slot, either emit $K_r$ and spend $r$
units of exponent, or stop with $-X_e$ and retain the subsequent slots.
Extract degree $b$. Paths finishing without a stop include the leftover $W^e$
and define $I_0$ via the $Y$ expression. Paths stopping once define $D_0$ via
the $X$ expression. Thus $I_0+D_0=\widehat A\,\mathrm{ev}_g$. The following
adjustment is necessary even on the constant monomial.

\[
 I=I_0+pD_A\,\mathrm{ev}_{0},\qquad
 D'=D_0+pD_A(\mathrm{ev}_g-\mathrm{ev}_{0}).
\]

Now $I(1)=A$, $D'(1)=0$ and $I+D'=A\,\mathrm{ev}_g$. The first map is entirely
on Bob's side. For $D_0$ count the explicit $W$ choices in the prefix and
subtract all selected $X$ degrees from the degree target. This gives at most
one new Bob coefficient, of exponent bounded by the number of occurrences. For
the paid part of $D'$ the single Bob entry is $D_A$. It forces a restart in a
continuing term. Thus every corrected pair, including a paid one, leaves at
most one incoming factor. An exponent-zero constant can be dropped when its
index is zero. Invalid degrees contribute zero.

\subsection{A sparse majority polynomial for a prime alphabet}

For $q$ words of $d$ digits, we need a function $\Phi$ equal to $\prod g_i$
whenever more than half the words equal $g$. At a single coordinate of $r$
surviving words, expand a scalar strict-majority rule (zero on failure) in the
following triangular basis. For each exponent vector with entries
$0,\ldots,p-1$, pair consecutive nonzero indices. Use

\[
 (z_i^b-z_j^b)z_j^c
\]

for a pair with exponents $b,c>0$, and the corresponding power at a singleton.
Reduce powers individually on the digit grid. Each basis element has its
designated top monomial with coefficient one, and all other monomials have
smaller support. In particular every term with a pair vanishes if that pair
agrees. Lagrange inversion and triangular elimination take $p^{O(r)}$ ring
operations.

There is a useful further normalization. The terms without pairs sum to a
constant plus a sum of one-variable functions. On the diagonal this sum is the
identity. Subtract its value at the first surviving variable, obtaining a sum
of differences of single-variable functions. Regard each difference as a new
pair with the first survivor. Consequently the only unpaired choice is to use
the first surviving variable once. This is needed for the pattern count in
Section~7.

For each term discard its paired words, then recurse on the next digit. Return
zero on no survivors and one on reaching the end with survivors. Every
nonvanishing paired term deletes at most one copy of the strict-majority word
per pair. The majority persists, proving the property by induction. Expand a
pair only after fixing its deletions. Individual exponents are below $p$. The
total occurrences are at most $(p-1)(d+q)$, as at most $q$ paired words are
deleted and there is at most one singleton per coordinate. The exceptional
coordinates, the deleted indices and any extra singleton at an exceptional
coordinate specify an expanded term in $O_p(q\log(d+q+2))$ bits. A separate
implementation in slot order needs $O_p(q+\log(d+2))$ active bits with
read-only tables.

Write $G=\prod_i g_i$ for the old product. For $q=\lfloor s/2\rfloor$ pairs
apply the maps independently to their formal copies of the old word. Expanding
$I=A\,\mathrm{ev}_g-D'$ gives

\[
\begin{aligned} G\prod_j A_j&=(\bigotimes_j I_j)\Phi\\
 &\quad+
 \sum_{2|J|\ge q}(-1)^{|J|+1}
 \left(\bigotimes_{j\in J}D'_j\otimes
       \bigotimes_{j\notin J} A_j\,\mathrm{ev}_g\right)\Phi .\end{aligned}
\]

For $0<2|J|<q$, fixing the other words at $g$ makes the function constant,
killed by each $D'$. This is equality of functions on a grid with a basis, so
the linear maps apply to the equality. The first term exits at Bob. Else leave
the two original incoming factors for a pair outside $J$. The new incoming
length is at most $s-\lceil\lfloor s/2\rfloor/2\rceil$. The unpaired factor
goes along on either kind of term.

Order the surviving incoming factors by group, then by original
position. Thus groups in $J$ contribute at most one each. Other
groups contribute two. Each occurrence uses at most two local
coefficients in a continuing step. At a stop it uses at most one
raw mask, and later slots are copied. The bound follows from the
occurrence count and Lemma~\ref{lem:window}.
\end{proof}

\subsection{Size bounds}

Each selected occurrence generates at most a constant number of old slots or
masks. Each ordinary absorption generates two slots plus a deferred
polynomial. A restart may also discharge older deferred factors. Tracking the
sum of active length, reserved factors and $t+1$ multiplies this bound by at
most a constant depending on $p,a$ per pass, including a restart. There are
$O(\log n)$ late passes per insertion and a fixed number of insertions. Hence
all lengths and their cumulative sums are polynomial before any dictionary
size is chosen. One can use a factor $100(p+1)^2$ per late pass with initial
budget $10(D+t+1)$ for start length $D$, and the same factor at an exit.
Padding to this bound is unnecessary. The more economical count is used only
to distinguish the two types of degrees in Section~7.

For each pair of owners, the dictionaries of a new sequence contain all
potential local names from the old sequences. The $E_h$ table may use
arbitrary polynomial work per slot, and the $D_A$ table uses only Bob's
dictionary. Their counts are polynomial in the old dictionary sizes and $L$.
Between restarts, all ordinary passes reuse the arrays. Per insertion there
are at most $a$ sequences, so these polynomial bounds compose only constantly
many times. The client reserves fresh arrays per stage and ordered pair,
including unused possibilities. Within a stage one may concatenate all
possible old dictionary entries at an owner. For Bob it is sufficient to
concatenate only his original incoming dictionary and possible remaining
powers or fusion corrections from his own earlier incoming lists. This
excludes any dependence of his input range on Alice's dictionary.

\section{Queries, privacy and decoding}

At a visit we may first defer a short subsequence of the incoming
list, to be inserted after all first visits. A deferred list is
owned by a server that did not become primary at that visit.
It cannot become primary before the list is processed. Indeed
the only possible new primary at a subsequent visit is that
visit's incoming server. Process deferred lists in original visit
order and skip empty lists. A successful visit moves ownership to
Bob. Leaving a list aside or taking an ordinary Alice exit keeps
ownership at Alice.
Every index in a word, including identities of exceptional entries, is
selected by a public expansion independent of the numerical values of the
queries. A zero keeps its position. Branches excluded by index bounds can be
discarded. Client coefficients at exits range over polynomial lists. There are
only constantly many exits, with restarts contributing no client weight. Use
one response coordinate per sequence of indices and owners, with scalar
products of their client coefficients used at reconstruction. Polynomial table
sizes suffice for this list. Internal paths and input positions index
summands, never transmitted coordinates.

A coordinate records the stage, ordered pair, exit side and
client weight index at each visit, with one distinguished symbol
for a skipped visit. It includes the dictionary stage of a weight
and the final owner. All indices are canonical, including the one
for weight one. For a weight on Bob's side the dictionary identifies
the single remaining power coefficient. For a weight on Alice's
side it identifies the actual power of $U$ in the exit formula.
A deferral uses the identity weight and a separate flag. The
coordinate does not record the sequence of individual passes.
At a record $z$, sum the public signed products of the final local
words in each coordinate. The client multiplies the recorded
weights to obtain that coordinate of $c_i$. This gives~\eqref{eq:unit}
since all paths in the same coordinate have the same weight.
Condition on past histories. If a coalition sees one endpoint of a fresh
array, that endpoint is uniform on the specified subgroup before the local
restoration, independently of even the full histories. Its local restoration
uses only its own past. If the coalition sees both, the translation is known
to it. This is also true for a fresh independent pad on a single pair of
entries. Induction from the initial block sharings proves perfect privacy
against any $k-1$ servers. All randomness is chosen before any answer.
Splitting, substitution and the exit identities preserve equality on every
tape. Terms carrying $a$ factors of $p$ vanish as full ring elements,
including paths with additional factors. This proves the asserted coefficient
identity once the preliminary pass schedule is specified.

\section{Uniform construction of the dictionaries}

A stage is a first visit or a subsequent insertion of a deferred
list. Reserve at most $2(k-1)$ stages with original visit indices
kept even when an insertion is skipped. For each stage and possible
ordered pair make up to $a$ collections of masks. The first one
handles the initial input and the others handle successive restarts.
A preliminary pass using independent pads in Section~7 has its own
collection. There are only constantly many such passes.

First bound the active and deferred lengths, cumulative occurrences
and exponents of retained incoming factors. The early estimates of
Section~6 or~7 and the recurrence in Section~3 give a polynomial
common cap $L$ independent of the dictionary sizes. Add $t+1$ to
the running total of lengths and cumulative occurrences and
multiply it by a large fixed constant at every pass or exit.
A late pass needs only a constant multiple of $d+s$ new positions.
Its next retained exponent counts explicit $W$ choices and is
bounded by the number of occurrences. A restart uses one bit
choice per discharged local factor. The bound covers $O(\log n)$
passes over all stages. The larger exponent $f+Qf'$ is internal
to a single step and never enters this recurrence.

Next construct dictionaries in stage and restart order. From
input ranges $m,u$ and $L$ compute $M,Q$. The numbers of rows,
coefficients and slots are polynomial in $m,u,L$. Include names
for individual entries, for correction functions with allowed
indices and for the bits used in a new sequence. A deferred
polynomial at an Alice exit contributes a signed coefficient of
$R_{r,k}$ or a product of a coefficient of $U$ and one of $P_r$.
At a Bob exit it contributes a signed coefficient of $R^C_{r,k}$
or $P^C_r$ and an $X$ degree. Include the individual names, never
an entry for an arbitrary product. Unions over predecessor
collections suffice. This increases a polynomial degree only a
constant number of times. The query includes the sampled and
translated arrays. Holders can compute the remaining local tables.
All polynomial operations, linear systems and coefficient lists
in query construction cost polynomial time in $n$. Public expansion
tables used to sum answers are separate from query generation.

The marked terms need not pass through any new private test. The client can
prepare every restart even if no execution uses it. For a fixed branch the
remaining precision need not be divided out of a path sum. One only divides
a local difference in the absorption or fusion formula, a
local power difference in Section~6.1, or a public scalar in a
small table, always after proving divisibility. In particular, the two
sides never divide a secret sharing by $p$. Taking a quotient of one component
of an additive sharing without this property would be invalid.

\section{Ordered evaluation of a unit answer}

Take $b=\lfloor\log n\rfloor$, $t=\lceil n/b\rceil$, $B=\lceil\log n\rceil$.
Visit the servers in order. During the first visits use only the early passes in this section. An incoming word still consists of original Boolean factors.
Finish a visit on a Bob exit or defer the residual incoming list once its
length is at most $t/B$. Discharge $H$ on the old side when deferring a list.
After all visits, insert each deferred list using Section~3. The current owner
is never a server with an unprocessed deferred list. This order prevents
polynomially long late words from entering any early pass.

\subsection{A local approximation over the ring}

A packet consists of $d'$ old digits. An approximant of accuracy $k'$ on $m'$
incoming bits has a Bob formula $F(u,v)$ in the bits and $v_{ji}=b_{ji}+u_j
g_i$, where $b_{ji}$ is the mask $B$ on the two names. Write $G$ for the
packet product and $U_J=\prod_{j\in J}u_j$. We require a public expansion of

\[
 R(k')=G U_{[m']}-F(u,b+ug^\top)
\]

in which every term either omits at least $k'$ distinct incoming positions or
contains an explicit factor $p$. In either case the remaining incoming factors
are a subsequence of the original bits. Use fresh formal variables for
occurrences and identify repeated names after proving the identity. Take
$F(0)=0$ when the accuracy parameter is zero. Pad a shorter approximant and
its residual on the right by the required incoming product.

There are two cases. Put $\ell=\lceil\log(2d)\rceil$ for the length $d$ of the
whole old word and use $m'=C(k'+\ell)$, $C=80p$. Both cases have $O_p(d'+k')$
output factors apart from incoming padding. The first is needed only with $d'$
and $k'$ bounded by a fixed power of $\log n$.

\pa{Small packets with $1\le k'\le d'$} Use the prime-field product formula of
Li~\cite[Section~7, Polarization and Homogenization]{Li} with accuracy $k'$ on
$40(p-1)(k'+\lceil\log(2d')\rceil)$ bits. The displayed lemma is phrased for
Boolean $g$. Its proof works for $g\in\mathbb F_p^{d'}$ because the preceding
digit-sum lemma explicitly treats every such center. The substitution
$V_i=\zeta g_i+\rho_i$ uses only membership in the base field. The incoming
positions are still Boolean. In particular the $v$-degree is at most
$d'+8(p-1)k'$, independent of $\ell$.

To see the point about the center explicitly, write $\sigma_p$
for base-$p$ digit sum. Li's row polynomial has constant term
$\prod_i g_i$ after translation by each such $g$, and every remaining
multi-index $\nu$ has $\sigma_p(|\nu|)\ge k'$. Homogenizing with
$Q'=p^{m_\star}-1$ with $m_\star=O(k'+\log(2d'))$ as in that proof leaves powers $\zeta^{Q'-|\nu|}$
of digit sum $(p-1)m_\star-\sigma_p(|\nu|)$. Frobenius makes each
digit position a linear form plus a constant on the input bits.
The same degree loss follows at every digit center. This is the
only extension of Li's prime-field formula we use.

   Following the divisibility argument of~\cite[Section~8]{Li}, lift the
expanded base-field polynomial coefficientwise to $R$ and substitute
$v=b+ug^\top$ over $R$ in the residual. Take the multilinear representative in
$u$. A coefficient indexed by a subset missing fewer than $k'$ positions is
zero as a function of all $g,b$ modulo $p$, by the lemma and Boolean
inversion. To expose that divisibility before summing paths, reduce each
positive power of an old symbol $x$ (a digit or a raw mask) to $x^{r}$ with
$1\le r\le p-1$ and $r\equiv e\bmod(p-1)$. Use the exact equation
$x^e=x^r+p\,((x^e-x^r)/p)$. A term using the quotient has an explicit mark and
names only one local function of the old symbol. In the remaining part,
collect like monomials. The reduced polynomial on the grid over $\mathbb F_p$
is identically zero, so each remaining coefficient is divisible by $p$. Mark
it and divide its public scalar. Terms already missing enough positions need
no reduction. This is a table computation on formal variables in
$2^{\mathrm{polylog}(n)}$ time and space, independently of the client.

   For a correction containing a marked quotient or a marked scalar, one may
restart immediately at the end of the pass without absorbing any newly created
masks in that pass. They are Alice's local entries. The previous deferred
product is still discharged. Otherwise ordinary masks go through Section~2. In
every case the old length charge is $O_p(d'+k')$.

\pa{Large accuracies $k'>d'$} For a single digit and accuracy $j$, use $2j-1$
bundles of $p-1$ positions. On the basis $1,x,\ldots,x^{p-1}$ of functions on
the digit grid, one bundle evaluates $x^b$ as the product of $v$ on its first
$b$ positions and of $u$ on the others. This is $U_{\rm
bundle}\,\mathrm{ev}_{g}$ plus a functional killing constants whose expanded
terms omit at least one position. Apply the tensor product of the bundle maps
to the scalar strict-majority function. If between one and $j-1$ of the
residual maps are used, a strict majority is fixed to $g$ and the term
vanishes. Thus the exact residual misses at least $j$ positions. There are
$p^{O(j)}$ terms. All choices can be processed with $O_p(j)$ bits and the
positions read once in order.

   Combine the $d'$ singleton formulas by the ordered composition below,
assigning $(p-1)(2e+1)$ positions to a singleton difference of orders $e+1,e$.
The total fits $(p-1)(d'+2k'-2)$. The number of lists of nonnegative budgets
with sum below $k'$ is at most $2^{d'+k'}$. Each formula can be expanded with
$O_p(d'+k')$ bits of state. One current old digit is enough while processing
its bundles.

The majority table for $2j-1$ bundles is public and indexed by
an exponent vector. One can sum the Lagrange coefficients over
all assignments yielding the desired majority value using
$O_p(j)$ bits. To expand the residual, on a bundle use either
$U_{\rm bundle}\mathrm{ev}_g$ or the sum of all substituted terms
that choose at least one pad. Retain sets of at least $j$ such
residual bundles and negate for the true value minus the formula.
The exponent vector and choices determine each emitted factor in
order. This computation can take $p^{O(j)}$ server time. It requires
no table of that size at the client.

\subsection{Ordered composition and the number of passes}

Take $s>t/B$, $h=\lfloor s/(8C)\rfloor$ and $r=\min(d,\lfloor h/\ell\rfloor)$.
Handle an empty old list directly. Divide the old list in order into $r$
nearly equal packets. For accuracy $h$ on a sequence of packets let the Bob
formula be the sum for $0\le e<h$ of the first difference $F_1(e+1)-F_1(e)$
times the suffix Bob formula at accuracy $h-e$. The first packet has length
$C(e+1+\ell)$ and the suffix starts immediately after it. The empty suffix
uses the product of all spare positions. The length is at most
$C(h+r(1+\ell))\le s$ for large $n$.

For the residual use $R_1(h)$ times the remaining true old product with its
right padding, plus the sum over $e$ of

\[
    (R_1(e)-R_1(e+1))\,R_{\rm suffix}(h-e).
\]

The empty sequence has zero residual. At order zero the approximant is zero
and the residual is the true padded product. For $e=0$ this uses the same
interval as the order-one term. Indeed, the same first difference equals
$R_1(e)-R_1(e+1)$ after common padding. Replacing the suffix by its true
product gives a telescoping sum. This proves the formula, including its signs.
Every unmarked summand misses at least $h$ distinct positions, because the two
intervals are disjoint. In a marked summand the incoming length never
increases. An unmarked move thus shrinks by a factor at most
$\theta=1-1/(16C)$, and there are at most $a-1$ nonshrinking moves. A
successful Bob formula finishes this visit. The whole argument works unchanged
on a selected subsequence, multiplying each summand by untouched factors and
merging any remaining subsequences in the original order.

There are $O_{p,a,k}(\log\log n)$ early passes across all visits, including
any fixed number of extra passes used for the scan. The sum of the input
lengths $s$ over these passes is $O(t)$ by geometric decrease between marks.
One pass multiplies the bound on the old length, reserved factors and $t$ by a
fixed constant, because the packet costs sum to $O_p(d+s)$ and the absorption
and exit costs are linear in that count. Consequently $d\le t(\log n)^{O(1)}$.
This bound follows before setting the array sizes. It implies $r\ge1$ and
packet length $d'\le 1+O(d\ell/s)=\mathrm{polylog}(n)$ when $r<d$. When $r=d$
the packet length is one. This justifies all the small tables. Constants can
be fixed using this recurrence and the finite fallback. Tables of
$2^{\mathrm{polylog}(n)}$ entries are server work only.

\subsection{Summing paths}

As in \cite[Appendix~B]{Binary}, use a weighted computation on names. At an
early pass keep the surviving incoming subset as bits relative to its parent
list. Store the chosen ordered budgets in unary, or just advance one packet at
a time. The packet boundaries in the old list depend on the predicted length,
checked when the list ends. At a small packet, buffer its old names, the short
incoming interval and one table index in $\mathrm{polylog}(n)$ bits. At a
large-budget packet use the singleton construction. Its lists, digit choices
and residual positions take $O_p(d'+k')$ bits with $d'<k'\le s$. For the
previously unmatched suffix in a residual, copy its old slots one by one. Each
use of the raw incoming list in a pass can be made in increasing order. For a
terminal product of a suffix or untouched factors use an extra ordered read.
Bit choices for the original expansions are stored per block. No pass needs a
table of all old names along its word.

The number and order of surviving incoming positions, the exit type, the
existence of a mark and whether a restart occurs can be predicted and verified
as the pass is streamed. Predict all deferred coefficient targets. Send the
chosen factors of $H$ forward as they are created, using the representation
dictated by the eventual exit. If the exit is Alice's, a restart, or a
deferral, use the local expansion of $S$. If it is Bob's use $\widehat S$,
accumulating the powers of $Z$ and $X$. These factors bypass subsequent
reductions of the same sequence. Their order relative to other output slots is
fixed by the delivery order. A new sequence treats them as ordinary names.
Atomically finish the remaining incoming checks even if a successor has
received no outputs. Require the end markers and all target and length checks
on every path. Reject a guessed event that did not occur. A reset schedule can
be fixed by the first marked pass, without splitting into cases according to
query values.

Initialize the machines in reverse order, deliver each emission
immediately, and resume the sender only after the recipient returns.
Send the first old word in order and close the machines in forward
order. Each receives a unique end marker even if it expected no names.
Count every delivery and check excess and shortfall.
Send coefficients of deferred factors directly to the first
machine of the next sequence or stage. Keep separate counters for
the tests $c'=c-\sum\Delta$ in individual passes. Test the total
$(Z,X)$ degrees only at the terminal target $(c_{\rm end},0)$
or $(c_{\rm end}-l,j)$ of the sequence, where $(j,l)$ is the
Bob exit index. A restart always uses the first target, including
all previous pending factors, then starts with $H=1,c=0$. The
new digit choices can be made on delivery. These rules impose
one order on products of local factors. Each accepting path has
one encoding of its verified predictions. Conversely every formal
summand with its chosen monomial occurrences has one such path.
A failure invalidates all downstream work even if some outputs
have already been delivered.

At late passes the incoming lists have length at most $t/B$. Use one exponent,
degree and flag tuple of $O(\log n)$ bits per pair. The geometric shrink
implies a total $O((t/B)\log n)$ bits, including the lists of names. Count the
terms of a stopped walk in old-slot order. The extra options
$D_A\mathrm{ev}_0$ and $D_A(\mathrm{ev}_g-\mathrm{ev}_0)$ require only the
selected occurrences and a flag for an empty monomial. The coefficient test of
Section~2 uses one extra signed counter per pass. Each pass has only
polynomially many output positions per path. For the $O(\log n)$ suspended
passes retain a pending emission and return address at each level. These use
$\mathrm{polylog}(n)$ bits. The old length and the length and degree of every
counter have public bounds. Counters for the clock and any public table index
also fit $O(t)$.

Thus a state needs $O(t)$ bits. Each transition, its enumeration, and each
path have time at most $2^{O(t)}$ including public coefficient calculations
and their lists. At transitions with a large table the path selects one entry
and advances. A path never loops through an exponential family of products of
tables. Input slot names are consumed once per pass, and all selected lists
and scalar checks have finite bounds. Sum weights in $R$ at equal state and
time, retaining multiplicities, then sum over the polynomial list of
coordinates. This gives $2^{O(t)}$ work and space for the entire unit answer.
Only the last owner's values are evaluated. Earlier machines pass names,
public scalars and indices, not private values.

Expand the public transition computation into a bounded clocked
machine with a single read or delivery per elementary step. Reject
predictions exceeding the public length bounds before allocating
them. Sum the states separately at each time, with a terminal
state that holds its weight until the clock expires. This proves
the unit-answer part of Theorem~\ref{th:pir}.

\section{A second query with polynomial preprocessing}

For preprocessing write each unit answer as a sum of at most
$N^\gamma$ products, for arbitrarily small fixed $\gamma>0$.
A product has $O(n)$ factors on bounded sets of original blocks.
One can tabulate every tuple of such factors. Bounding the number
of summands requires separating the indices of incoming factors
from those of a potentially much larger old dictionary.

This proof uses the mask and late reduction in Sections~2--3. It does not need
the small-packet lemma or early state bound in Section~6. It follows the
factorization in \cite[Section~5]{Binary} with the changes below. Here the
parameters $\eta$ and $b_0$ are fixed in that order and $t=\lceil
n/b_0\rceil$.

\pa{Preparation}
In the first visits use only independent one-time pads per pair of names.
While a list has $s>\eta t$ bits, group the old word consecutively into
packets of $\lceil 8/\eta\rceil$ entries, allowing a shorter last packet. Express each packet product
as a sum of binary digits of the product times powers of two, choosing one
digit per term. Each digit is a single local table entry. There are at most
$s/2$ packets for large $n$. For a digit $g\in\{0,1\}$ take the multilinear
Boolean majority polynomial with integer coefficients on $2j-1$ variables.
Substitute the homogeneous version with factors $v=b+ug$ on selected positions
and $u$ elsewhere. It has accuracy $j$ exactly in $R$. Indeed the expansion
about $g\mathbf 1$ is constant on Boolean perturbations of weight below $j$
(use perturbations of $-1$ at the all-ones center). The coefficients of all
positive degrees below $j$ vanish by inversion with signs. Ordered composition
with accuracy $\lfloor s/4\rfloor$ fits in $s$ positions since the packet
count plus twice the accuracy minus two is at most $s$.

A successful expansion leaves at most one local factor per position. For the
residual, expand the substituted formula and retain only monomials missing the
required number of positions. Each retained position contributes at most one
raw pad or old digit to Alice. Repeat on the surviving incoming subsequence.
Discarding high support here uses exact cancellation, without any division.
After $O(\log(1/\eta))$ rounds per insertion the remaining incoming list has
length at most $\eta t$. All preliminary terms together number
$2^{O_{k,p,a,\eta}(t)}$. The old word has at most $t$ slots. Each name depends
on at most $K=O_{k,p,a,\eta}(1)$ blocks. The order of packets assigned to the
incoming positions is nondecreasing. For a pass that ends the visit keep this
order too. These statements follow directly by counting packet products and
the disjoint ordered intervals. Fresh pad dictionaries grow polynomially
because the number of rounds and the packet lengths are fixed.

\pa{Restriction}
Fix all blocks that supply a deferred name, paying at most $2^{k\eta b_0t}$
assignments. In windows of $\lceil\log n\rceil$ blocks pack a deferred list
into products of $\lfloor\lceil\log n\rceil/b_0\rfloor$ bits, allowing a shorter last product in each window.
Initially the incoming dictionary includes the block labels, the subset in the
window, the share indices and one of a fixed number $c$ of digit labels per
selected position. Its size is bounded by

\[
 \lceil t/\lceil\log n\rceil\rceil\,2^{\lceil\log n\rceil}
 (c\,2^{b_0})^{\lfloor\lceil\log n\rceil/b_0\rfloor}
 = n^{O_{p,a}(1)} .
\]

The initial number of incoming factors per deferred visit is
$s_0=O(1+(1/b_0+\eta)n/\log n)$, with an absolute implied constant. Now use
only the late algorithm. Its length caps and the incoming dictionary
exponents, even after restarts, depend only on $k,p,a$. This follows by
induction from Section~3. A restart that follows a fusion correction puts its
Bob entry into an incoming list derived only from the previous Bob dictionary.
A restart for an absorption error creates extra Alice names but no additional
Bob names. New old dictionary exponents may depend on $\eta,b_0$.

\pa{Patterns and interpolation}
For clarity the following accounting specifies what is allowed to depend on
the old names. Use the public pattern and parent-to-children tables of
\cite[Sections~5.4--5.5]{Binary}. Include the majority exceptions from
Section~3, the group subset and the type of each walk. For an ordinary
success, guess the residual exponent and residual target and require sums of
the selected steps and degrees to match the initial totals. For a stop also
guess its position, remaining exponent, the explicit $W$ count and the
outgoing coefficient degree. Enforce the same prefix tests through the stop,
with its $X$ degree included. Positive step sizes guarantee no overspending on
a prefix. The signs of $X_0$, continuing terms and stops are local scalars. A
paid functional fixes either the zero evaluation, which tests an empty
monomial, or the ordinary digit evaluation, and a single Bob correction.
Guesses for these choices require $O(1)$ extra bits per group.

For a copy outside $J$ keep its original incoming factors.
The incoming list after a stopped walk depends only on the
guessed prefix count and outgoing degree, never on old names.
For $D_0$ with no stop position there is no option. For the
marked part of $D'$ on an empty monomial the two evaluations
cancel. A positive power from a prefix has the form
$[T^{b^\prime}]W^r$ with $r$ the number of explicit $W$ choices.

At a pass specify whether to use an error from Section~2 and list its
occurrence positions. There are at most $a-1$ paid positions on a contributing
branch. Record whether the sequence restarts. All other occurrences enter the
same additive shift test of Section~2, with zero shift for copies. A paid
occurrence selects its degree and correction entry locally, contributing that
degree to the sum. At every exit or restart impose the degree checks for $H$
or $\widehat H$. When a slot is an ordinary copy, an exponent-zero padding
slot or part of a product of variable arity, use fixed positions with ones
where necessary. The padding slots are real inputs on later passes. A real one
is an entry of the initial dictionary. A new digit chosen after a restart is a
unary function of a single local name. The bit index can be selected locally
with the appropriate scalar. Empty structural options contribute zero. One may
allocate a bounded number of children per occurrence for the active slots and
for reserved factors. For a position with no selected occurrences the product
is one. No option takes two different old occurrences as arguments. In
particular $E_h$ uses a single slot name and fixed row and degree indices,
even though its evaluation uses an entire local dictionary.

Every additive check has a target independent of the record bits still free.
Convert the signed shifts to nonnegative exponents by adding a fixed offset
per occurrence. Mark choices by monomials, take the coefficient of the target
and implement it by tensor products of univariate interpolation grids. Bounds
on degrees cover all choices including those failing another check. The number
of variables per group is constant, each of degree at most $n^{O_{k,p,a}(1)}$.
The checks with larger degrees involving $m,M$ occur a constant number of
times per pass, never per group. Thus the logarithm of the total pattern and
grid count is at most

\[
 O_{k,p,a}(s_0\log n)+O_{k,p,a,\eta,b_0}(\log^2 n).
\]

Here we used the geometric sum of the incoming lengths, the sparse majority
normalization, and $O(\log n)$ passes. The public tables costing $p^{O(s_0)}$
fit this estimate.

For the interpolation ring take $S=R[x]/(f)$, lifting a monic irreducible over
$\mathbb F_p$ of degree $O_{k,p,a,\eta,b_0}(\log n)$ large enough for the
largest grid. Distinct residue-field representatives have unit differences.
Indeed a lift of an inverse modulo $p$ can be corrected by a finite geometric
series since $p^a=0$. The usual Lagrange polynomials therefore give exact
interpolation. A deterministic search for the defining polynomial by
enumeration and trial division costs $\mathrm{poly}(n)$ for fixed parameters.

For totals with required values $w_j$ mark an option contributing
$d_j$ by $\prod_j X_j^{d_j}$. For grid sets $E_j$ larger than
the degree bounds the test on the sum $F$ of marked products is
\[
 [X^w]F=\sum_{\xi\in\prod_j E_j} F(\xi)
 \prod_j [X_j^{w_j}]\prod_{\substack{e\in E_j\\e\ne \xi_j}}
                \frac{X_j-e}{\xi_j-e}.
\]
At a grid point the tests become local multiplicative weights,
with one additional scalar for the grid.

At a grid point sum all options for a single occurrence, multiplying the child
tables within an option. Multiply those sums across the occurrences of the
parent. Tabulate backwards for all polynomially many possible names, with
reserved children bypassing the intervening passes. The only numerical leaves
are the final owner's entries. The induction in \cite[Section~5.5]{Binary} now
gives a scalar times at most $t$ root functions, one per old name after the
preliminary stage. All of these functions can be evaluated in
$\mathrm{poly}(n)$ time per input. This remains true on a paid branch, where
the table for the previous sequence ends at the individual names used in the
new sequence.
More explicitly, for slot name $\lambda$ at node $x$ tabulate
\[
 f_x(\lambda)=\prod_{\text{occurrences }i\text{ of }x}
   \sum_{\theta\in\Theta_i(\lambda)} w_{i,\theta}
         \prod_{y\text{ child of }i}
        f_y(\lambda_y(\lambda,\theta)).
\]
An empty product is one. Use a final leaf's numerical value as
its table. The set $\Theta_i(\lambda)$ lists the local choices
for occurrence $i$ with signs and marks. The children include the
reserved factors of $S$ or $\widehat S$. Each child has a unique
parent occurrence even when names repeat. The product of sums
expands into exactly the marked products with multiplicity. Apply
this argument in reverse creation order, absorbing trees independent
of the remaining record bits into the scalar. Thus only preliminary
roots can still depend on the free blocks.

\pa{Reduction to bounded tables}
Project onto the constant basis coefficient of $S$ to recover a value in $R$.
A product of $r$ extension elements of degree $D$ can be interpolated using
$1+r(D-1)$ points in a fresh extension with sufficiently many distinct
residues. Use the degree-below-$D$ representative for each factor and apply
the desired linear functional, after reduction modulo the original defining
polynomial, to each power of the indeterminate. This is an identity over $R$
obtained by interpolation over the new extension followed by a projection
fixing $R$. It needs no embedding between extensions.

Pad the number of roots to a power of two $r\in[t,2t]$. First use this change
of extension to reach degree $C'\log(2r)$ for an absolute large constant $C'$.
For fixed parameters $1+r\,O_{k,p,a,\eta,b_0}(\log n)$ fits that grid for
large $n$. At a node of height $j$ with two product halves $x,y$, expand the
functional as $\psi(xy)=\sum_l\chi_l(x)\psi(e_l y)$ in a free-module basis.
Change the extensions of the two halves to degree $C'j$ by interpolation. The
number of choices at this node has logarithm $O_{p,a}(j+1)$. Summing over the
tree costs $O_{p,a}(t)$ bits. Apply the leaf functionals directly. This is the
ring version of \cite[Section~5.6]{Binary}. It gives products of
bounded-alphabet truth tables on the original supports, including overlapping
ones.

For every label and possible tuple of these tables store the linear form on
the database obtained by multiplying the table values at each allowed index
and summing the weighted records on the restriction. The table arguments take
$O(t\,2^{b_0 K}\log |R|)$ bits, hence $O(n)$ at fixed parameters. The layout,
basis choices, label loops and support sets are public. Preprocessing and
storage are polynomial in $N$. Enumerate the labels at query time, compute
their truth tables and read one stored value each. This includes the address
cost. Contributions go to their fixed coordinates by addition. The logarithm
of online work is at most

\[
 k\eta b_0t+O_{k,p,a,\eta}(t)+
 O_{k,p,a}(s_0\log n)+O_{k,p,a,\eta,b_0}(\log^2 n).
\]

Choose $\eta$ small and then $b_0$ large, before fixing the query. The
coefficient of $n$ can be made smaller than any prescribed $\epsilon>0$. The
same argument applied at a unit input includes no database setup. It gives an
arbitrarily small fixed exponent for this family.

\section{A scan over a fixed ring}

The circuit of~\cite[Section~7]{Binary} uses the weight
restrictions of Lee~\cite{Lee}. We use Sch\"onhage's signed
identity at $x=1$ in the form of~\cite[equation~(2) and
Lemma~5.1]{Lee}. We justify the extension to $R$.
The equality of tensor coefficients over the integers is needed
both for the forward scan and for its transpose. With $A$ of
size $2\times3$, $B$ of size $3\times2$, and $C$ of size
$2\times2$, all indexed from zero, take the five terms

\[
\begin{aligned}
 &(a_{00}+a_{01})(b_{10}+b_{00})c_{00}\\
+{}&(a_{00}+a_{02})b_{20}(c_{00}-c_{10})\\
+{}&(a_{00}+a_{11})(b_{10}-b_{01})c_{01}\\
+{}&(a_{00}+a_{12})(b_{20}+b_{01})(c_{01}+c_{10})\\
-{}&a_{00}(b_{10}+b_{20})(c_{00}+c_{01}).
\end{aligned}
\]

The expansion consists of the six trace terms
$\sum_{i,j,l}a_{ij}b_{jl}c_{li}$ on the support
$a_{00},a_{01},a_{02},a_{11},a_{12}$,
$b_{00},b_{01},b_{10},b_{20}$ and $c_{00},c_{01},c_{10}$, and

\[
 a_{01}b_{00}c_{00}-a_{11}b_{01}c_{01}
 +a_{12}b_{01}(c_{01}+c_{10})+(a_{12}-a_{02})b_{20}c_{10}.
\]

The first four extras strictly increase the nonzero indicator of the $A$
column relative to the $B$ row. None decreases it. After equating those
weights the final two extras strictly increase the $C$ row relative to the $B$
column. Equal weights eliminate them as well. This proves the two restrictions
over $R$. The embeddings in~\cite[Section~7]{Binary} use permutations,
copies and zero padding. The two restricted maps are bijections
on their selected supports. The third input can be copied to
several positions. Transposition sums these copies and preserves
the asymptotic wire count. The signs
do not change any support, layer count, generation cost or transpose count.
For constant $R$, pack each digit plane of $\Theta(n)$ instances in a word. A
fixed addition, subtraction or multiplication table has a constant Boolean
circuit, so all lanes can execute that operation in $O_R(1)$ word operations.
Use the same bit-plane layout to store consecutive records. If the input uses
consecutive fixed-width cells one can instead keep a constant number of
fixed-offset bits per cell, applying masks and shifts within each cell. All
materialized linear transforms are over $R$.

\subsection{Separating two intervals of reads}

We apply the ordered cut of~\cite[Appendix~F]{Binary} to the
machines of Section~6. A cut concerns when the algorithm reads
the record index. A later use of a stored name needs no read.

On a tile of $f=C_1 t$ free low bits, leave the $O(\log n)$ lowest address
bits for the word lanes. For every initial visit perform at most $J$ extra
early passes on the whole blocks in this free suffix outside the lane bits.
Stop these passes at length $t/B$. On a continuation merge positions in their
original order. Rejoin the unselected factors on a Bob exit. Then perform the
ordinary Section~6 schedule. This adds constantly many passes per visit.
Predict the surviving selected positions and their values, check the positions
against the actual survivors, and test the values by single-bit equality
factors. At most $a-1$ failures of contraction can occur. For $J\ge a$ the
external guesses cost at most

\[
 2^{k\theta^{J-a+1}f+O_{k,p,a,J}(t)}.
\]

After the guessed positions all further reads of them use the guesses. A visit
ending before the cutoff uses no survivor guesses. Passes with a large
singleton budget read the bundles in order. Other packets have only
$\mathrm{polylog}(n)$ names and can be buffered. Masks and quotient names are
transfers of indices. Even a table of local corrections is addressed by those
indices, with no new record reads. Empty packets, untouched factors at an
early exit, the initial list, and the final direct reads need at most a
constant number of additional ordered sequences per visit. There are
$r=O_k(J+1)$ nondecreasing sequences over the selected region. An incoming
position read earlier on one pass can occur again on a later pass, which has
its own sequence. Emitted slots do not add a read sequence.

Use $h=4r^2+4$ intervals of whole blocks, each with $\ell'=f/h-O_{k,J}(\log
n)$ bits. For a path record the changes of the current interval at each
sequence, including the sequence identity. The trace length is at most $rh$. A
pair of sequences sees at most $2h-1$ pairs of positive current labels. Thus
some unordered pair of intervals is never concurrently present. Select the
first such pair from the trace. Checkpoint the entire state just after
changing a label and before reading the symbol. Include pending deliveries,
predictions, end tests and clock. Sum all paths from each checkpoint to the
specified next change, with matching states. The last segment must accept. A
segment reads at most one of the two chosen intervals. Multiplying the segment
sums over $R$ is valid by concatenation, and each accepting path has one trace
and one set of matching states. These statements are unchanged when parallel
transitions have opposite signs. They use no nonzero-value test on a private
entry. Include the external equality factors on their respective sides.

For fixed outside bits the resulting terms are $U(i)V(j)$, with their output
coordinates recorded. Adding the checkpoint costs changes only the
$O_{k,p,a,J}(t)$ term in the external exponent. Each factor costs
$2^{O_{k,p,a,J}(t)}$ to compute. These constants need not depend on $C_1$
since the original public length bounds cover the whole address. Choose $J$
first with $k\theta^{J-a+1}<1/(500h)$, possible as $h$ is quadratic in $J$.
Next choose $C_1$ large enough to bound both the term count and factor costs
by $2^{\ell'/100}$, with slack for the polynomial reply list.

Take the narrow circuit of~\cite[Section~7]{Binary} with
$d=\lfloor\ell'/4\rfloor$, $m'=\lceil5d/6\rceil$, $I=2^{m'}$,
$J'=2^{m'+\lfloor\log\binom{d}{m'}\rfloor-4}$ and
$K=2^{\lfloor(d-m')/2\rfloor}$. Its width allows an additional $2^{\ell'/200}$
independent requests in separate columns. The dense side uses $O(dIJ')$ wires
and the two thin transforms use $O(IJ')$ each, by the same support counts as
\cite[Sections~7.1--7.3]{Binary}. Matrix indices occupy substrings of the two
intervals. For $P=2^f/(IJ')$ remaining assignments, outside work is bounded by
\[
P(I+J')K2^{\ell'/100} n^{O(1)}+2^{6d}n^{O(1)}=o(2^f/n).
\]
There are constantly many pairs. The low bits are all instance bits and
therefore already packed. Work per tile is $O((P/n)dIJ')=O(2^f/\log n)$ words.
Store a tile, the tables and circuits in $2^{O(t)}$ bits. Precomputing the
dense transform instead takes $O(N)$ bits and leaves $O(N/n)$ online word
operations. A single read suffices in either layout.

For the larger-batch option take $f'=\lceil\delta n\rceil$ with
$0<\delta<\min(1,\tau/2)$. Track an additional fixed $J_\star$ ordinary early
passes per visit on all blocks, then guess the full remaining list, including
any list already deferred. Its exponent cost is at most
$k\theta^{J_\star-a+1}n+O_{k,p,a,J,J_\star}(t)$. Enlarge $J_\star$ until this fits the new
interval budget, as above. With $\ell'=\Theta(n)$ a positive power of $N$
requests now fits, and the same count gives $O(N)$ raw or $O(N/n)$ encoded
words. These are evaluations of the same queries. Independent client coins
give product privacy even on repeated indices.

\subsection{Scanning the second query}

For the family of Section~7 use the cut of \cite[Section~6]{Binary} before the
table lookup. Its hypotheses are the nondecreasing packet order within each
pass and bounded support of each preliminary slot. Choosing a bit of a packet
product changes neither. A pass or original list contributes one source, so
there are $O_k(1+\log(1/\eta))$ sources. Partition the free bits into
$h=O_k(1+\log^2(1/\eta))$ intervals as in~\cite[Section~6]{Binary}, marking blocks crossing a
boundary and the bounded number of packets crossing a source boundary. This
fixes only constantly many bits for the chosen parameters. No surviving slot
then reads both members of an absent interval pair. The later unary tables
cannot enlarge its support. Keeping the restriction indicators as one-bit
factors gives the required separated products. The logarithm of the label
count divided by $n$ is bounded in the limit by
$C_{k,p,a}\eta+C_{k,p,a,\eta}/b_0$. Because $\eta h\to0$, choose $\eta$ then
$b_0$ to fit the preceding narrow circuit and the online target at the same
time. Use the signed version above. This gives the two larger-batch bounds of
Section~1.

This completes Theorem~\ref{th:pir}. The cost statements use
constant-size ring cells. For a general fixed group use a fixed
product of cyclic components. For a cyclic component of order $p^e$ with
$e\le a$, perform all integer linear transforms directly modulo
$p^e$, including the dense transform before storage. Equivalently
one may lift representatives temporarily if one reduces every
stored value and every output to the component precision. Reduction
$R\to\mathbb Z/p^e\mathbb Z$ commutes with addition and scalar
multiplication. A choice of representatives need not be additive.
The stored encoding is thus a homomorphism on the actual database
group, independently of the temporary lifts.

\section{Additive point functions and private tables}
\begin{proof}[Proof of Theorem~\ref{th:dpf}]
Let $\mathcal A$ be a fixed family of allowed corruptions, closed under
subsets, in which no two allowed sets cover the parties. Use one virtual PIR
server per maximal set $S$, placing its query at all parties outside $S$.
Share each coordinate of $c_S\beta$ independently and uniformly by addition
among those same holders. Here $\beta$ is an arbitrary group payload, and ring
scalars act on the primary component. Each party returns the sum of its inner
products with the virtual unit answers. For any maximal coalition $T$ the
query for $T$ is absent and every weight sharing has at least one unobserved
summand. Even conditional on the queries, the seen pieces carry no information
about the weights. Together with PIR privacy this hides the address and the
value perfectly, including zero. The sole-maximal-set case can use a trusted
holder outside it. This is the replicated holder argument of
\cite[Section~6]{Z}.

The keys and expected generation cost are polynomial in $n$. Use Section~6 for
$2^{O(n/\log n)}$ single-point time. For the full table multiply each column's
left vector by its holder weight, supply the two thin inputs and take the
transpose of the dense map. The same input-independent wire count and lane
order apply. Accumulate the constant number of contributions into each tile
before writing in order. Thus the same keys give $O(N/\log n)$ packed word
operations and $2^{O(n/\log n)}$ scratch. The identical calculation works for
the sum of up to $2^{c n/\log n}$ independently shared weighted points in one
scan, with the request count multiplying the key length. If a single party is
trusted, it writes the vector directly in packed order. For a subpolynomial
batch it can initialize and update a packed tile using a list of the points.
\end{proof}

Suppose the sum of the logarithms of all block domain sizes
is $O(n)$, as for a partition of the address. In place of a block unit vector one can share any fixed-ring table on that
block and multiply across blocks. Group consecutive small tables until the
logarithm of their joint size reaches $\lfloor\log n\rfloor$. For tables of at
most polynomial size in $n$ this keeps the grouped entries polynomial and the
number of groups $O(n/\log n)$. This gives private conjunctions and products
of unary tests. For nonuniform block widths the point and elementary
full-enumeration bounds follow immediately. The aligned packed scan above was
proved for the regular layout.

\section{Conclusion and Open Questions}
Fixed finite abelian groups admit exact linear retrieval with
polylogarithmic communication and additive point functions with
polylogarithmic keys under the two-set condition. Separating
a local correction from an ordinary mask step lets us retain
bounded server work at prime powers.

Can the polynomial degree be made independent of the group
exponent? Can a single query support both subpolynomial point
evaluation and an arbitrarily small polynomial online exponent
with polynomial storage? The scan bounds also leave open how
small one can make the polynomial communication degrees.

\appendix
\section{An explicit two-server batch exponent}
\begin{theorem}
For fixed $G$ and $0<\tau\le1$ a two-server protocol with the
privacy, correctness and client bounds of Theorem~\ref{th:pir}
answers up to $N^{\min(\tau/12,1/18)}$ requests with $O(N^\tau)$
temporary bits per server. It uses $O(N)$ word operations on
random-access raw data or $O(N/n)$ on a sequential linear encoding
of $O(N)$ bits. The raw scan can be sequential for $N^{\tau/18}$
requests.
\end{theorem}
\begin{proof}

The three-block identity in \cite[Theorem~F.3]{Binary} counts an all-equal
owner assignment three times. Over the integers the exact formula, with $l$
the index outside $\{i,j\}$ and $\delta_i=X_{i,1}+X_{i,2}$, is
\[
 \prod_{i=1}^3(X_{i,1}+X_{i,2})=
 \sum_{i<j}\sum_{h=1}^2 X_{i,h}X_{j,h}\delta_l
 -2\sum_{h=1}^2 X_{1,h}X_{2,h}X_{3,h},
\]

The additional two products correct exactly the assignments with three equal
owners. Their coefficient is zero in characteristic two. To preserve the order
needed by the scan, use a partial expansion for each $X_{i,h}$.

\pa{Postpone late passes}
Split the padded address cyclically into three equal parts as in
\cite[Theorem~F.3]{Binary}. On each part use independent block sharings and
the first visits of Section~6, stopping before the late algorithm. The partial
sum $X_{i,h}$ consists of the terms whose current owner is $h$. A term
includes a scalar, a client weight if applicable, an ordered word of length
$t(\log n)^{O(1)}$ at $h$ and at most $t/B$ original factors at the other
server. The label $h$ records only the current owner. It makes no assertion
that the entire partial sum is computable there. The equality
$\delta_i=X_{i,1}+X_{i,2}$ is exact since both partial lists are retained.
There are only polynomially many client indices. These partial expansions use
no scan-specific extra passes.

For a pair product in the displayed identity concatenate its two old words at
$h$. For the remaining part use an independent raw expansion, appending the
factors at $h$ and keeping the other factors of that part as the new incoming
list. Apply Section~6 to this list. All the small postponed lists from the
pair travel untouched during this step. If ownership changes to the other
server, append the postponed lists to its local output instead. Otherwise
concatenate them with the new residual list. In an all-equal product
concatenate the three old words at $h$ and retain the three small lists. Now,
and only now, use Section~3 on a list of length at most $3t/B$. Use fresh mask
families for these outer steps and include all possible local names. The
length on entry to any early step was $t(\log n)^{O(1)}$, the only requirement
on $d$ in Section~6. Only constantly many dictionaries and client indices have
been combined. Conditional translation thus gives the same perfect privacy.
Polynomial degrees may be much larger than the published binary degrees.

\pa{A cut despite the postponed lists}
Fix the third value, the case, all client indices and the final reply
coordinate. Predict the complete small postponed lists including their names.
This costs $O(t)$ bits since each of the $O(t/B)$ entries has a polynomial
alphabet. Verify them during the production of their respective words, even if
the word is empty. Produce the first word completely before the second. The
third word in an all-equal case comes last. The outer machine reads the
concatenated old slots in order. A packet spanning the boundary is just a
partly filled buffer in its state. Its other inputs depend only on the fixed
third value and the predictions. This includes any earlier access to the
postponed lists in a later insertion. The state of the whole restricted
computation at the boundary takes $O(t)$ bits. Its past involves no value from
the second part, and its future no value from the first other than this state.
If a slot is emitted during an exit before the last producer check, the
producer must still drain and verify its checks. Use a unique boundary
immediately after the first end check and before any second-part read.
Multiplying sums at equal boundary states and summing states gives at most
$2^{O(t)}$ separated terms, with factor cost $2^{O(t)}$. Assign the all-equal
cases to a fixed pair orientation. This establishes the single boundary needed
for the wide circuit.

\pa{Batch cost}
Use the global coloring and transposed tensor product of
\cite[Theorem~F.3]{Binary}. The signed five-term tensor has exactly the same
retained supports and coloring constraints. Hence for side $s=2^{\lfloor\beta
n\rfloor}$ there is width at least $s^{.17}$ and at most $s^{.18}$ after
padding. The two thin transforms use $O(s^2)$ wires and the dense one
$O(s^2\log s)$, with uniform generation cost $o(s^3)$. For $0<\tau\le1$ take
$\nu=\min(\tau/12,1/18)$ and choose $\nu/.17<\beta<\min(\tau/2,1/3)$. All
labels for $N^\nu$ requests fit since $N^\nu 2^{O(t)}\le s^{.17}$ eventually.
Form the matrices on the two varying parts at each third value, with their
high bits fixed. The $O(N/s^2)$ matrices per orientation require
$O((N/s)s^{.18}2^{O(t)})=o(N/n)$ thin preparation. Group $\Theta(n)$ third
values per word. Raw gathering is constant work per cell by the three
spreading tables of~\cite[Theorem~F.3]{Binary}. The remaining circuit costs
$O(N)$ word operations, and $s^2 n^{O(1)}$ temporary bits suffice. The
corresponding transformed dense matrices occupy $O(N)$ bits, take $O(N)$ word
operations to build and need $O(N/n)$ word operations in a sequential online
scan. Buffering the original tiles instead yields a raw sequential scan for
$N^{\tau/18}$ requests by choosing $\tau/(18\cdot .17)<\beta<\tau/3$.

At $\tau=2/3$ this gives $N^{1/18}$ independent requests in $O(N)$
random-access raw or $O(N/\log N)$ sequential encoded word operations per
server. Communication per request is polylogarithmic without a small explicit
polynomial degree. For four holders tolerating one corrupt holder, give each
of the two virtual queries to a separate pair and split its client
coefficients times the payload within that pair. Transpose as above to get the
full domain of the sum of $N^{1/18}$ weighted points in $O(N)$ word operations
per holder, allowing random access to the output.
\end{proof}

\section{Formal verification}\label{app:lean}
The companion file \texttt{Arithmetic.lean} uses Lean 4.36.0
and Mathlib. In namespace \texttt{ArithmeticPIR} the identities
are universal over a commutative ring. They use Mathlib's ring
normalization, finite sums and elementary arithmetic. The file
imports no theorem asserting a PIR or point function construction.

\begin{itemize}
\item \texttt{shifted}, \texttt{commonMask} and \texttt{commonStep}
verify the local cancellations in the translated coefficients.
\texttt{slotWalk} proves the telescope for arbitrary $e\ge0$,
$W,g$ and a sequence $X$ with $X_0=-g$.
\item \texttt{correction} assumes $a=b+tc$ and proves its
multiplicative expansion. \texttt{packet}, \texttt{twoDigits}
and \texttt{paired} check the two-factor splitting, the expansion
with two multiples of a fixed element and a difference identity.
\texttt{valuationCut} assumes $p^k=0$ and $k\le d$ and concludes
$p^d a=0$ for every $a$.
\item \texttt{signedTensor} checks all twelve terms of the signed expansion. \texttt{threeBlocks} checks the
corrected three-part identity of Appendix~A.
\end{itemize}
The proofs of the residue constraints, divisibility, majority
construction, interpolation, privacy, resource bounds and
composition are on paper. The Lean statements do not formalize
the complete algorithms. The finite tests in the companion
repository exercise particular instances of the identities.
\end{document}